\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{When is quantum information gain positive? A threshold at two posterior odds}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{2 January 2027}

\usepackage{amsmath,amssymb}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\newcommand{\TableLayout}{\centering\captionsetup{position=top}}
\AddToHook{env/table/begin}{\TableLayout}
\AddToHook{env/table*/begin}{\TableLayout}
\AddToHook{env/thebibliography/begin}{\interlinepenalty=10000\relax}
\IfPackageLoadedTF{longtable}{%
  \usepackage{booktabs,colortbl}
  \AddToHook{env/longtable/begin}{\captionsetup{position=top}}
  \setlength{\LTcapwidth}{\textwidth}
  \newenvironment{numericaltable}[3]{%
    \fontsize{10bp}{14bp}\selectfont
    \setlength{\tabcolsep}{0.5em}
    \begin{longtable}[c]{#1}%
      \TableHead{#2}{#3}%
    }{%
    \end{longtable}%
  }
  \newcommand{\TableHead}[2]{%
    \caption{#1}\\
    \toprule
    \rowcolor{accent!8}#2\\
    \midrule
    \endfirsthead%
    \caption[]{#1 (continued)}\\
    \toprule
    \rowcolor{accent!8}#2\\
    \midrule
    \endhead%
    \bottomrule
    \endfoot%
  }
}{}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}

\newcommand{\TableHead}[2]{%
  \caption{#1}\\
  \toprule
  #2\\
  \midrule
  \endhead%
  \bottomrule
  \endlastfoot%
}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  A source prepares a quantum register from a classical input.
Can the register carry more information about one observation
than about another? We prove that positivity is recursively
enumerable complete even when every posterior has two possible
inputs and uses one of two prescribed rational odds up to reversal.
One choice makes positivity decidable. The hard instances have
a constant gap for each fixed pair of odds and no classical gain. The reduction extracts
a common coloring even when the informative part of a state
has arbitrarily small mass.

\end{abstract}

\section{Can a register prefer one observation?}

Suppose each observation leaves two possible letters.
With odds $2:1$ the more likely letter has probability $2/3$.
Changing the names of the letters merely reverses those odds.
Allowing odds $3:1$ as well changes the decision problem.
\[
\begin{array}{ccl}
\{2:1\} &\longrightarrow&\text{positivity is decidable},\\
\{2:1,\,3:1\}&\longrightarrow&\text{positivity is undecidable}.
\end{array}
\]
Both rows allow reversal and arbitrary finite register dimension.
The numbers are illustrative. Any two distinct rational choices
up to reversal suffice. It is the availability of a second bias,
even one close to the first, that matters.
The intermediate reduction allows four letters per posterior.
The full source alphabet can be larger.

Beigi and Gohari~\cite[Theorem~3]{bg} compare classical and
quantum auxiliary systems. We ask a decision question about a
given law. A constant preparation always ties. Consequently a
tiny useful part of a state could decide the sign, even if most
of the register carries no information about either observation.

For a rational law of finite \(X,Y,Z\) prepare an arbitrary finite dimensional state of \(Q\) from \(X\) alone. In nats set

\[ V=\sup_{Q-X-(Y,Z)} [I(Q;Y)-I(Q;Z)] .\]

Let \(V_c\) denote the same supremum for classical \(Q\). A constant preparation gives zero in both models.

\begin{statementblock}{Theorem}{binary}{Two choices of odds}

Both \(V>V_c\) and \(V>0\) are RE-complete under computable many-one reductions. Hardness holds with \(V_c=0\), uniform \(X\), conditionally independent \(Y,Z\) given \(X\) and every posterior of \(X\) given either observation supported on two distinct letters. Any two prescribed rational odds, distinct up to reversal, suffice. With just one such choice positivity is decidable. For each such fixed pair of odds there is a rational \(\epsilon>0\) for which the reduction gives either \(V=0\) or \(V>\epsilon\). Consequently even a finite multiplicative approximation by a rational number is impossible, for any factor that may depend on the input, if the algorithm must return zero at zero and a positive answer at positive values.

\end{statementblock}

The dependence on the odds is necessary. If both choices have minority probability at most \(\nu\le1/2\), the Markov condition gives

\[ I(Q;Y)-I(Q;Z)\le I(Q;X)-I(Q;Z)
 = I(Q;X\mid Z)\le H(X\mid Z)\le h_2(\nu),\]

where \(h_2\) is binary entropy in nats. This tends to zero.

RE denotes the recursively enumerable sets. We first prove hardness with at most four letters, then remove the extra letters. The reduction is computable. We give no running time or numerical value of the gap.

We start with the coloring problem of Culf and Mastel~\cite{cm}.
A reward pays for distinguishable labels. Penalties force a common
reference, while Frenkel's testing formula~\cite{fr} lets us compare
all errors with the mass that actually earned the reward.

\section{Input from graph coloring}\label{sec:1}

On a finite graph draw an edge \(vw\) with rational weights summing to one. Write

\[ g=\inf_{d,P}\mathbb E_{vw}\sum_{a=1}^3
             d^{-1}\operatorname{Tr}(P_{va}P_{wa}),\]

where each vertex has a partition of the identity into three projections. Its classical analogue \(g_c\) is the minimum probability that a coloring gives both endpoints the same color.

\href{https://arxiv.org/pdf/2410.21223v2\#page=58}{Culf and Mastel, v2, Theorem 8.7} give RE-hardness of \(g=0\) versus \(g>\delta\) for some \(\delta>0\). Use the assignment version. By Definitions 2.4, 3.3 and 4.11 (pp. 12, 14, 25), each variable has the three spectral projections of an order-three unitary. The defect of a forbidden answer pair is \(\tau((P_{va}P_{wa})^*P_{va}P_{wa})=\tau(P_{va}P_{wa})\). Taking the best matrix block of a finite trace gives the same infimum. Enumerate the bounded sampler\textquotesingle s random tapes and combine equal edges, or use the explicit multiset in Corollary 4.18. Discard unused vertices. A loop rules out zero, so replace an input containing one by the uniform complete graph on four vertices. The zero infimum need not be attained.

Give half the edge weight to a fixed disjoint graph with \(g=0\) but \(g_c>0\). Such a graph must exist, since otherwise a classical coloring test would decide the preceding promise. Fix any one as a finite constant of the reduction. Tensoring strategies with identities permits arbitrarily small losses on both components simultaneously whenever both infima vanish. Thus \(g_c\) is always bounded below by a positive constant, while \(g\) is zero or bounded below by a positive constant according to the input. Fix a common lower bound \(\gamma>0\) for these two positive cases.

Use triples \(z\) as follows. Sample an edge. With probability one half use the three color labels of a uniform endpoint. Otherwise choose a uniform color and use its labels at both endpoints and a fresh label private to that edge and color. Write \(\mathbb E_i\) for sampling a triple and then a uniform label in it. Repeated labels have one state \(A_i\) throughout. Put \(F_z=\sum_{i\in z} A_i/3\) and \(\chi_z=S(F_z)-\sum_{i\in z}S(A_i)/3\), with \(S\) von Neumann entropy.

\section{Charging only the part carrying information}\label{sec:2}

Include two extra states \(B,T\). Let

\[ J_\lambda(A,B)=S(\lambda A+(1-\lambda)B)-\lambda S(A)-(1-\lambda)S(B),
 \quad J=J_{1/2},\quad j=(\log2)/2.\]

Put

\[ \begin{aligned}
 p_i&=J(A_i,B)/j,\quad p=\mathbb E_i p_i,\\
 H_i&=J(A_i,B)-J_{1/4}(A_i,B),\\
 L&=\mathbb E_i H_i+
      \big[\mathbb E_i J(A_i,B)-\mathbb E_z J(F_z,B)\big]
      +\mathbb E_z J(F_z,T),\\
 W&=\mathbb E_z\chi_z-cjp-KL .
 \end{aligned}                                                    \tag{1}\]

All three penalties in \(L\) are nonnegative by the scalar calculation below, convexity of \(J\) and nonnegativity of \(J\), respectively. The quantity \(p\) is a scale and can exceed one.

We will show that for fixed positive rational \(c<(\log3)/j\) sufficiently close to that endpoint and sufficiently large integer \(K\), positive \(W\) is impossible if \(g\ge\gamma\), or for classical rows if \(g_c\ge\gamma\).

Conversely, when \(g=0\) take a sequence of colorings with loss tending to zero. Sum three cyclic relabelings so each projection has rank \(d/3\). For each private label take a rank-\(d/3\) projection orthogonal to both endpoints. Set \(\rho_i=3P_i/d\). Their average \(M_z\) on each triple satisfies \(\mathbb E_z[d\operatorname{Tr}M_z^2-1]\to0\) by expansion. This bounds the mean divergence to \(I/d\) by \(\log x\le x-1\). Thus mean triple information tends to \(\log3\), since the individual entropies are \(\log(d/3)\). Use \(A_i=(1-r)B\oplus r\rho_i\) with \(B\) supported on the first summand and \(T=(1-r)B\oplus rI/d\). Then \(\mathbb E J(F_z,T)\to0\) since the midpoint minimizes mean relative entropy to a common state. Also \(\mathbb E\chi_z\to r\log3\) and the middle penalty vanishes exactly. In both \(J\) and \(J_{1/4}\) the disjoint summand contributes \(rj\), while the first summand contributes \(O(r^2)\). Hence \(\lim W=r(\log3-cj)+O((1+c+K)r^2)\), uniformly over the graphs. A fixed sufficiently small \(r>0\) gives a positive gap.

\subsection{What the two binary tests force}\label{what-the-two-binary-tests-force}

For states \(A,B\) set \(X=A/2\), \(F=(A+B)/2\). The convex function \(t\mapsto\operatorname{Tr}(X-tF)_+\) has slopes \(-1,0\) outside \([0,1]\). Its distributional second derivative is a probability law of mean \(1/2\). For \(r\) with this law the function equals \(\mathbb E(r-t)_+\) by integration from the right. Every real linear combination of \(X,F\) therefore has the same trace of its negative part as the scalar combination of \(r,1\) has in expectation. By \href{https://arxiv.org/pdf/2208.12194\#page=6}{Frenkel\textquotesingle s integral formula, Theorem 6} the same transfer holds for relative entropy of a mixture against \(F\), since the integrand uses only these negative parts. Taking \(a=2r\) and \(b=2-2r\) gives scalar densities \(a,b\ge0\), \(a+b=2\), each of mean one, matching all \(\operatorname{Tr}(A-tB)_+\) by \(\mathbb E(a-tb)_+\) and all \(J_\lambda\) by the means of

\[ f_\lambda(a,b)=\lambda a\log a+(1-\lambda)b\log b
        -(\lambda a+(1-\lambda)b)\log(\lambda a+(1-\lambda)b).\]

For the latter identity sum the two weighted divergences to \(F\) and subtract the divergence of the mixture to \(F\). The scalar law is separate for each pair.

Let \(h=f_{1/2}-f_{1/4}\). At \(b=1\) its second derivative in \(s=a\) is

\[ \frac1s\left(\frac1{2(s+1)}-\frac3{4(s+3)}\right).\]

It changes sign from positive to negative at three. The function and its first derivative vanish at one and its slope tends to zero at infinity. By homogeneity \(h>0\) except at \(a=b\) and \(b=0\), where it vanishes. It is quadratic near equality on \(a+b=2\).

Consequently if \(p>0\) and \(\mathbb E_iH_i=o(p)\) along any sequence, the combined scalar laws weighted by \(f_{1/2}/(jp)\) concentrate at \((2,0)\). Indeed \(h/f_{1/2}\) is bounded away from zero outside each neighborhood there, by its positive limit at equality. For any continuous \(k(a,b)=O((a-b)^2)\) near equality,

\[ \mathbb E_i\left|\mathbb E_{A_i,B}k-\tfrac12 k(2,0)p_i\right|=o(p).
                                                               \tag{2}\]

The ratio \(k/f_{1/2}\) is bounded and tends to \(k(2,0)/(2j)\) there. In particular \(\operatorname{Tr}(A_i-uB)_+=p_i+o(p)\) in mean absolute error, uniformly for \(u\) in compact subintervals of \((1,\infty)\) by monotonicity.

\subsection{A relative upper bound for the triple information}\label{a-relative-upper-bound-for-the-triple-information}

For \(i\in z\) and \(\sigma=\operatorname{sign}(t-1)\),

\[ D(A_i\Vert F_z)=\int_0^3
      \operatorname{Tr}[\sigma(A_i-tF_z)]_+\,\frac{dt}{t}.\]

Indeed use the scalar testing law for \(A_i/3,F_z\) and integrate \(s\log s-s+1\) twice about one, using \(0\le s\le3\). Split the operator before taking its positive part,

\[ A_i-tF_z=(1-t/3)(A_i-tB)+
       (t/3)\sum_{l\in z\setminus\{i\}}\big((3-t)B/2-A_l\big).
                                                               \tag{3}\]

Maximizing each test separately bounds \(\mathbb E\chi_z\) by the averaged scalar expectation of

\[ k(a,b)=\int_0^3\left[
 (1-t/3)(\sigma(a-tb))_++
 (2t/3)(\sigma((3-t)b/2-a))_+\right]\frac{dt}{t}.\]

This is continuous. Near zero the first positive part is at most \(tb\). Near \(a=b\) both terms are supported within \(O(|a-b|)\) of \(t=1\) with height \(O(|a-b|)\). Also \(k(2,0)=2\log3\). Thus \(\mathbb E\chi_z\le C p\) always by comparison with \(f_{1/2}\).

Suppose the asserted exclusion of positive \(W\) fails along rational \(c\uparrow(\log3)/j\) and \(K\to\infty\). Take winning rows with \(W>0\) and the relevant coloring loss at least \(\gamma\). Then \(p>0\) and \(L=o(p)\). By (2) the upper bound is \(p\log3+o(p)\), and (1) forces its total slack to be \(o(p)\). All estimates below are in the indicated averages and allow \(p\to0\).

\subsection{Extracting the same part of every row}\label{extracting-the-same-part-of-every-row}

Choose one \(t\in[3/2,2]\) at which the mean slack in (3) is \(o(p)\). Use \(Q_{zi}={\bf1}_{A_i-tF_z>0}\) for the maximizing test on the left. Each summand on the right has nonnegative slack, and both coefficients are bounded below. In particular

\[ \operatorname{Tr}Q_{zi}(A_i-tB)=p_i+o(p)\]

in mean absolute error. Comparing this test at \(t-1/4\) with the optimal value there gives \(\mathbb E\operatorname{Tr}Q_{zi}B=o(p)\). The other two slacks then give \(\mathbb E\sum_{l\in z\setminus\{i\}}\operatorname{Tr}Q_{zi}A_l=o(p)\).

Use the same positive part for every occurrence of label \(i\),

\[ C_i=(A_i-2B)_+,\quad T_i=(2B-A_i)_+,\qquad
 R_i={\bf1}_{A_i-2B>0}.\]

By (2), \(\operatorname{Tr}C_i=p_i+o(p)\) in mean absolute error and \(\mathbb E_i\operatorname{Tr}R_iB=o(p)\) by the same shifted test. For any projection \(U\) we have

\[ \operatorname{Tr}UT_l
 \le 2\operatorname{Tr}U(I-R_l)B(I-R_l)
 \le 4(\operatorname{Tr}UB+\operatorname{Tr}R_lB).
                                                               \tag{4}\]

The first bound compresses \(2B-A_l\) to the complement of \(R_l\). The second expands \(U(I-R_l)\sqrt B\) in Hilbert-Schmidt norm. Since \(C_l=A_l-2B+T_l\), the tests \(Q_{zi}\) distinguish the \(C_i\) within triples with total mean error \(o(p)\). Indeed

\[ \mathbb E_{z,i}\left[
   \operatorname{Tr}(I-Q_{zi})C_i+
   \sum_{l\in z\setminus\{i\}}\operatorname{Tr}Q_{zi}C_l\right]=o(p).
                                                               \tag{5}\]

Here and below averaging the other two labels has the same marginal as averaging the first.

We must still show the triple averages of these positive parts agree. The middle penalty in (1) is the integral of

\[ \mathbb E_z\left[
 \tfrac13\sum_{i\in z}\operatorname{Tr}(A_i-uB)_+
                   -\operatorname{Tr}(F_z-uB)_+\right]\]

against \(du/(2u(1+u))\). Indeed the scalar function \(f_{1/2}(u,1)\) has this second derivative and vanishing value and slope at one. Integrate twice about one, use homogeneity and the testing law, then cancel the affine correction on \(u<1\) by averaging. The integrand is nonnegative. Choose \(u\in[3/2,2]\) with integrand \(o(p)\) and set \(P_z={\bf1}_{F_z-uB>0}\). Using the individual slacks and shifting by \(1/4\) as before gives

\[ \mathbb E_z \operatorname{Tr}P_zB=o(p),\qquad
 \mathbb E_z \operatorname{Tr}P_z F_z=p+o(p).\]

For independent \(z,z'\) the last penalty in (1) gives \(\mathbb E\|\sqrt{F_z}-\sqrt{F_{z'}}\|_2^2=o(p)\) by comparing each root to \(\sqrt T\) via the root of the respective midpoint, using \(\|\sqrt A-\sqrt R\|_2^2\le D(A\Vert R)\) for states. Thus also

\[ \mathbb E\operatorname{Tr}P_z F_{z'}=p+o(p),\qquad
 \mathbb E\|P_z(F_z-F_{z'})P_z\|_1=o(p).                         \tag{6}\]

Indeed \(P_z\sqrt{F_z}\) has mean squared norm \(p+o(p)\) and replacing \(z\) by \(z'\) inside the root costs \(o(p)\) in mean squared norm. Apply Cauchy-Schwarz to the difference of their products with their adjoints.

Write \(G_z=\sum_{i\in z}C_i/3\). For \(w=z\) or \(w=z'\) we claim \(\mathbb E\|G_w-P_zF_wP_z\|_1=o(p)\). By (4) replacing \(F_w\) by \(G_w\) inside the compression costs \(o(p)\) in mean trace norm. As \(\mathbb E\operatorname{Tr}G_w=p+o(p)\), (6) and the preceding estimates imply \(\mathbb E\operatorname{Tr}(I-P_z)G_w=o(p)\). Removing the compression therefore costs \(o(p)\) by factoring \(G_w\) into its square roots and applying Cauchy-Schwarz again. This proves the claim and, by (6),

\[                   \mathbb E\|G_z-G_{z'}\|_1=o(p).              \tag{7}\]

An absolute error estimate here would lose the conclusion when \(p\) tends to zero.

\section{From the extracted rows to a coloring}\label{sec:3}

Put \(m=\mathbb E\operatorname{Tr}G_z=p+o(p)\), \(X_i=C_i/(3m)\) and \(F=\mathbb E G_z/m\). Thus \(F\) is a state, although the \(X_i\) need not have equal traces. Equations (5) and (7) give vanishing mean discrimination error and \(\mathbb E\|\sum_{i\in z}X_i-F\|_1=o(1)\).

For clarity, these estimates suffice even without individual trace normalization. In each triple insert \(Q_{zi}+(I-Q_{zi})\) between \(\sqrt{X_i}\) and \(\sqrt{X_l}\) for \(l\ne i\). By Cauchy-Schwarz and (5) the trace norm of each such product, averaged over ordered pairs, is \(o(1)\) since the mean sum of traces is one. Thus the Gram matrix of the row \((\sqrt{X_i})_{i\in z}\) differs from its block diagonal by \(o(1)\) in mean trace norm. Write the row as \(H\). In the tripled space choose a unitary sending the zero-padded \(H\) to \(\sqrt{H^*H}\) by polar decomposition. By the Powers-\/-Stormer inequality \(\|\sqrt A-\sqrt B\|_2^2\le\|A-B\|_1\), this last matrix approaches the diagonal of the three \(\sqrt{X_i}\) in mean squared norm. Pulling the coordinate projections back gives a partition \(D_{zi}\) on the same enlarged space for every triple with \(\mathbb E\sum_{i\in z}\operatorname{Tr}(I-D_{zi})X_i=o(1)\). Put \(C=\sum_{i\in z}X_i\). Since \(\sqrt C\ge\sqrt{X_i}\), we have \(\operatorname{Tr}\sqrt C\sqrt{X_i}\ge\operatorname{Tr}X_i\). Replacing \(\sqrt C\) by \(\sqrt F\) and inserting \(D_{zi}\) between the roots costs \(o(1)\) in mean by the same inequality and Cauchy-Schwarz. Expanding the squares gives

\[ \mathbb E_z\sum_{i\in z}
     \|D_{zi}\sqrt F-\sqrt{X_i}\|_2^2=o(1).\]

Here is why a single spectral cut works. Write \(U={\bf1}_{F>t}\). For each \(P=D_{zi}\) expansion in an eigenbasis of \(F\) gives

\[ \int_0^\infty\|(I-U)PU\|_2^2dt
 =\tfrac12\sum_{a,b}|\lambda_a-\lambda_b||P_{ab}|^2
 \le\|[\sqrt F,P]\|_2\sqrt{\operatorname{Tr}FP}.\]

Factor the eigenvalue difference and apply Cauchy-Schwarz. By the displayed approximation and adjoints this leakage tends to zero in integrated mean. For two occurrences of the same label in an endpoint and edge triple the integrated squared distance of the compressions is also negligible on average, since it is at most \(\|(P-P')\sqrt F\|_2^2\).

Round the three compressions \(A_i=UP_iU\) to a partition on \(U\). Write \(l_i=\operatorname{Tr}(A_i-A_i^2)\), the leakage. Rounding \(A_1\) at \(1/2\) costs at most \(l_1\) in squared norm. The resulting projection \(B_1\) satisfies \(\operatorname{Tr}B_1A_2\le2l_1\). Compress \(A_2\) off \(B_1\). This costs at most \(4l_1\) by blocks and increases its leakage by at most \(2l_1\). Round there and take the complement for the third outcome. The total squared cost is \(O(\sum l_i)\). Thus the rounded occurrences still agree in integrated mean square. The endpoint projections in each edge triple are orthogonal. Replacing them by their vertex occurrences therefore gives integrated mean squared product norm \(o(1)\). Since \(\int_0^\infty\operatorname{rank}U\,dt=1\), some nonzero cut has normalized loss \(o(1)\), contradicting the graph gap.

For classical rows one can keep the partitions diagonal throughout. Assign each coordinate to a label of largest \(X_i\) there. The lost mass is bounded by the sum of the pairwise minima, which vanishes in mean by (5). At each coordinate the vertex partitions give a classical coloring. If an edge has a conflict then at least one of its two occurrences of that color differs from the assignment in the edge triple. The mean squared estimate above bounds the \(F\)-probability of each mismatch in the edge, endpoint and color average by \(o(1)\), by comparing both occurrences to \(\sqrt{X_i}\). Some coordinate thus gives \(g_c=o(1)\).

Either conclusion contradicts the fixed lower bound. This proves the claimed exclusion and fixes a single pair of rational constants \(c,K\) for both models.

\subsection{Realizing the signed objective}\label{realizing-the-signed-objective}

Expand (1) as a signed sum of entropies of mixtures of the rows. All coefficients are rational since \(jp_i=J(A_i,B)\). The positive and negative lists have the same total weight \(M\) and the same weighted input vector, because each entropy difference individually has zero net vector. Keep the lists without canceling terms, so \(M\) is positive and bounded by a constant depending only on \(c,K\). The posterior weights, up to permutation, belong to the fixed list

\[ (1),\quad (1/2,1/2),\quad (1/4,3/4),\quad (1/3,1/3,1/3),
 \quad (1/2,1/6,1/6,1/6).\]

For each list sample a term proportionally to its weight and sample the input from that term\textquotesingle s mixture. Use the positive list index as \(Z\) and the negative one as \(Y\), coupling them independently given their common input \(X\). Then \(I(Q;Y)-I(Q;Z)=W/M\).

To make \(X\) uniform, replace each label by a number of copies proportional to its rational marginal, using a common denominator. In every posterior choose one uniform copy independently for each distinct label and include these choices in the corresponding observation. Both lists now have the same uniform input. Couple them independently given this input again. Copying rows preserves any old value. Conversely the new objective is the expectation of the old objective when one random copy per label is used throughout. This works because the objective is a sum of separate posterior entropies. It preserves both suprema exactly.

Finally \(V\) is lower semicomputable by enumerating dimensions and preparations from normalized nonzero Gram matrices of rational complex matrices. Continuity in each fixed dimension and computability of entropy there suffice. The classical \(V_c\) is computable. Indeed a classical auxiliary gives a convex decomposition of the input law into posteriors, and its objective is the average of \(H(Z\mid Q=q)-H(Y\mid Q=q)\) plus \(H(Y)-H(Z)\). The posterior and this scalar statistic lie in affine dimension at most \(|X|\). Caratheodory\textquotesingle s theorem and compactness give an equivalent auxiliary with at most \(|X|+1\) letters. Optimize over its stochastic matrices using uniform polynomial approximations to scalar entropy and real quantifier elimination. This proves semidecidability of both strict inequalities. They coincide on the reduction since \(V_c=0\).

\section{Two letters per observation suffice}\label{sec:4}

\textbf{Binary refinement.} Both sign tests remain RE-complete with the same promises, including an absolute positive gap, when \textbf{every} posterior has exactly two distinct letters with odds either \(1:1\) or \(1:3\). In fact any two distinct rational odds up to reversal suffice, whereas a single choice makes \(V>0\) decidable. The terms involving \(F_z\) in (1) cost three or four letters. We replace them by comparing each pair in a triple and each label to \(T\). The first comparisons separate the labels. The second must force the same reference on the separated parts, even though their total mass is unknown.

\subsection{A binary objective}\label{a-binary-objective}

Keep \(p,H_i\) and write \(q=J(T,B)/j\). Sample \(z\) as before and a uniform ordered pair \(i,l\) of different labels in it. Set

\[ \begin{aligned}
 R&=\mathbb E J(A_i,A_l),\quad U=\mathbb E_i J(A_i,T),\\
 L'&=\mathbb E_i H_i+J(T,B)-J_{1/4}(T,B),\\
 W'&=R-cjp-KL'-d(U-jq/3),\quad a_*=\tfrac12\log(3/2).
 \end{aligned}\]

Take rational \(d\downarrow0\), positive rational \(c\) with \(d^2<\log2-da_*-cj<2d^2\), and integers \(K\) sufficiently large depending on \(d\). We show that one fixed choice works.

For \(g=0\) use the same direct sums as in (1), with mass \(r\). On the second summand the information deficit of any pair, times \(2/3\), is at most the deficit of its triple by the chain rule. Thus \(R\to r\log2\). Also \(jp=jq=rj+O(r^2)\) and \(L'=O(r^2)\). On the second summand each row has density three on one third of the uniform reference, zero elsewhere. Thus

\[ U=r[f_{1/2}(1,1/3)+f_{1/2}(0,2/3)]=r(a_*+j/3).\]

So the limiting gain has slope greater than \(d^2\) at \(r=0\). For fixed parameters one small \(r\) works for all graphs.

\subsection{Extracting distinguishable parts}\label{extracting-distinguishable-parts}

Suppose along the parameter sequence \(W'>0\) with \(g\ge\gamma\), or with classical rows and \(g_c\ge\gamma\). Put \(\mu=p+q>0\). The split (3) for a pair uses

\[ A_i-t(A_i+A_l)/2
  =(1-t/2)(A_i-tB)+(t/2)((2-t)B-A_l).\]

The same test integral on \([0,2]\) bounds \(R\) by the mean of

\[ k_2(a,b)=\int_0^2\left[
 (1-t/2)(\sigma(a-tb))_++
 (t/2)(\sigma((2-t)b-a))_+\right]\frac{dt}{t}.\]

As before this is continuous, quadratic in order near equality and \(k_2(2,0)=2\log2\). Thus \(R\le C p\) and \(L'\le C'\mu/K\). Choose \(K\to\infty\) so large that the integral bound is at most \(p\log2+d^2\mu\). Indeed \(|k_2-2 f_{1/2}|/f_{1/2}\) is bounded and vanishes at \((2,0)\). Off any neighborhood of that point \(f_{1/2}\) is bounded by a constant times \(h\). First choose the neighborhood for error \(d^2\mu/2\), then \(K\) for the rest.

Positivity now implies

\[ R=p\log2+o(\mu),\quad U\le a_*p+jq/3+O(d\mu).                 \tag{8}\]

The integral slack is \(o(\mu)\). Apply (2) with error \(o(\mu)\) to the \(A_i\) and to \(T\), valid since \(L'=o(\mu)\) by the same bounded ratio argument. With \(C_i,R_i\) as above define \(C_T=(T-2B)_+\) and its support \(R_T\). We obtain

\[ \mathbb E_i\operatorname{Tr} C_i=p+o(\mu),\quad
 \operatorname{Tr} C_T=q+o(\mu),\quad
 \mathbb E_i\operatorname{Tr} R_i B+\operatorname{Tr} R_T B=o(\mu).\]

Choosing \(t\in[3/2,7/4]\) with mean slack \(o(\mu)\) gives (5) for pairs with error \(o(\mu)\) by the same shift and (4). Hence the Gram argument applied to \(C_i/\mu\) gives partitions \(D_{zi}\) on a common dilation with \(\mathbb E_i\operatorname{Tr}(I-D_{zi})C_i=o(\mu)\). Here \(\mathbb E_i\) retains the sampled triple. For classical rows use the diagonal maximum rule.

To capture all four parts without accumulating mass from \(B\), take

\[ P_z={\bf1}_{R_T+\sum_{i\in z}R_i\ \ge\ \eta}\]

with \(\eta\downarrow0\) slowly enough that \(\mathbb E_z\operatorname{Tr}P_z B=o(\mu)\), possible by the preceding support bound. For any of these supports \(R_s\), \(\|(I-P_z)R_s\|^2\le\eta\) in operator norm by compressing the sum to \(I-P_z\). Hence removing \(P_z\) from \(P_z C_s P_z\) costs at most \(2\sqrt\eta\operatorname{Tr}C_s\) in trace norm. By (4), writing \(A_T=T\), we have in mean

\[                  \|P_z A_s P_z-C_s\|_1=o(\mu)                 \tag{9}\]

for \(s=i,T\). This common compression is needed because positive parts need not preserve operator order.

\subsection{Why the reference has exactly the right mass}\label{why-the-reference-has-exactly-the-right-mass}

Pass to a subsequence with \(p/\mu\to\alpha\), \(q/\mu\to\beta\). Write \(w(t)=1/(2t(1+t))\). The binary testing formula gives \(U=\int_0^\infty m(t)w(t)\,dt\), where \(m(t)=\mathbb E_i\operatorname{Tr}[\sigma(A_i-tT)]_+\). For \(t>1\) test with \(P_z D_{zi} P_z\). For \(t<1\) use \(P_z(I-D_{zi})P_z\). By (9) and discrimination, the first effect captures mean \(A_i\)-mass \(p+o(\mu)\) and \(T\)-mass \(q/3+o(\mu)\), the latter because the \(D_{zi}\) partition the identity. The second captures \(o(\mu)\) and \(2q/3+o(\mu)\) respectively. Fatou\textquotesingle s lemma therefore gives

\[ \begin{aligned}
 \liminf U/\mu
 &\ge \int_0^1 (2t\beta/3)w(t)\,dt+
       \int_1^\infty(\alpha-t\beta/3)_+w(t)\,dt\\
 &\ge 2j\beta/3+\int_1^3(\alpha-t\beta/3)w(t)\,dt
   = a_*\alpha+j\beta/3 .
 \end{aligned}\]

By (8) both bounds are sharp. The second requires the affine function to change sign at three, so \(\alpha=\beta=1/2\). Also \(m(3)=o(\mu)\). Otherwise along a further subsequence \(m(3)/\mu\) stays above a positive constant, and monotonicity on \((1,3]\) strictly improves the first integral bound just below three.

Compress \(A_i-3T\) by \(P_z\) and apply (9). By the variational formula this gives \(\mathbb E_i\operatorname{Tr}(C_i-3C_T)_+=o(\mu)\). Put \(b=\operatorname{Tr} C_T\sim p\), \(F=C_T/b\), \(X_i=C_i/(3b)\) and \(E_i=(X_i-F)_+\). Then the mean sum over each triple of \(\operatorname{Tr}E_i\) tends to zero, and that of \(\operatorname{Tr}X_i\) tends to one. Since \(F+E_i\ge X_i\),

\[ \operatorname{Tr}\sqrt{F+E_i}\sqrt{X_i}\ge\operatorname{Tr}X_i .\]

Replacing the first root by \(\sqrt F\) and inserting \(D_{zi}\) between the roots costs \(o(1)\) in mean sum by the square root inequality, discrimination and Cauchy-Schwarz. Expanding squares gives \(\mathbb E_z\sum_{i\in z}\|D_{zi}\sqrt F-\sqrt{X_i}\|_2^2=o(1)\). The same spectral cut or diagonal argument contradicts the graph gap.

\subsection{Removing singletons without creating a gain}\label{removing-singletons-without-creating-a-gain}

Expand \(W'\) as before. Double every label and average each term over uniform copy choices. For a singleton with coefficient \(b<0\) use the entropy of its two copies\textquotesingle{} midpoint instead. For \(b>0\) use \(M b\) times the average entropy of the two mixtures with odds \(1:3\) and \(3:1\), minus \((M-1)b\) times the midpoint entropy. Both changes preserve the signed input vector and can only decrease the objective for a sufficiently large fixed integer \(M\). Indeed

\[ \frac{f_{1/4}+f_{3/4}}{2 f_{1/2}}\le\theta<1\]

uniformly by strict concavity in the prior away from equal densities and the limiting ratio \(3/4\) at equality. Use the scalar testing law and \(M(1-\theta)\ge1\). Identical copies attain equality throughout. Thus the optimum is unchanged. The two lists have bounded total mass since all parameters are fixed. Normalize and uniformize as before, preserving the odds and the positive gap without an additive offset.

\subsection{Any two distinct odds work}\label{any-two-distinct-odds-work}

Fix \(0<\lambda<\nu\le1/2\) rational. The same proof works for posteriors with smaller atom \(\lambda\) or \(\nu\), with a gap that may depend on these two numbers. Here are the changes to the \(1/4,1/2\) proof.

\begin{itemize}
\tightlist
\item
  Write \(j_x=-x\log x\), normalize \(p,q\) using \(J_\nu,j_\nu\), and use \(H=\rho J_\nu-J_\lambda\), \(\rho=j_\lambda/j_\nu\), on both kinds of row against \(B\). Its scalar integrand again vanishes at equality and at \(b=0\), and is positive elsewhere. Indeed \(f_x(s,1)''=x(1-x)/(s(xs+1-x))\). The numerator of the combined second derivative over a common denominator is affine, positive at one with negative slope, since \(j_x/(x(1-x))\) decreases and \(j_x/(1-x)\) increases. The limiting first derivative is zero as before.
\item
  Use \(J_\nu\) in \(R\) and replace \(\log2\) by \(j_\nu+j_{1-\nu}\). For completeness, the triple contains the biased pair ensemble with weight \(1/3\) and a residual ensemble. Conditioning on the ensemble flag can only lower the label entropy given the register, so three times the triple deficit bounds the pair deficit. For soundness split each divergence to the pair mean using \(x=\nu,1-\nu\) respectively,

  \[ A_i-t(x A_i+(1-x)A_l)
   =(1-xt)(A_i-tB)+(1-x)t((1-xt)B/(1-x)-A_l).\]

  The resulting scalar bound on \([0,1/x]\) is again of quadratic order near equality. At \((2,0)\) it is \(2\int_1^{1/x}(1-xt)\,dt/t+2(1-x)=-2\log x\). Averaging with weights \(\nu,1-\nu\) gives the asserted coefficient of \(p\). A fixed interval inside \((1,1/\nu)\) in the first split suffices for discrimination, shifting by less than its distance from one.
\item
  Use \(U=\mathbb E_i J_\nu(A_i,T)\). Integrating the displayed second derivative twice about one gives testing weight \(w_\nu(t)=\nu(1-\nu)/(t(\nu t+1-\nu))\). Set

  \[ a_*=\int_1^3 w_\nu(t)\,dt,\qquad
   b_*=\tfrac23\int_0^1 t w_\nu(t)\,dt-
        \tfrac13\int_1^3 t w_\nu(t)\,dt.\]

  Replace \(jq/3\) in the charge by \(b_*q\). On the direct sums \(U=r(a_*+b_*)\) by the same testing formula. The lower bound after (9) is now \(a_*\alpha+b_*\beta\), again strict unless \(\alpha=\beta\) since the weight is positive.
\item
  To keep all coefficients rational, choose \(c\) rational with \(d^2<j_\nu+j_{1-\nu}-da_*-cj_\nu<2d^2\). Round \(\rho\) up and \(b_*/j_\nu\) down to rationals within \(d^2/(10Kj_\nu)\) and \(d/(10j_\nu)\) respectively, using the latter coefficient on \(J_\nu(T,B)\). This only lowers the objective and costs at most \(3d^2/10\) in its slope on the direct sums.
\item
  In the singleton step replace the midpoint entropy by the average at priors \(\nu,1-\nu\), and use \(\lambda,1-\lambda\) for the positive term. The ratio of the two symmetrized informations (smaller prior over larger) is uniformly below one by the same strict concavity, with limit \(\lambda(1-\lambda)/(\nu(1-\nu))\) at equality.
\end{itemize}

\subsection{One unordered pair of probabilities makes positivity decidable}\label{one-unordered-pair-of-probabilities-makes-positivity-decidable}

Suppose every posterior uses the same probabilities \(x,1-x\) on two distinct letters, \(0<x\le1/2\). Collect the signed output weights (from \(Z\) minus \(Y\)) in \(c_{ij}\) for mass \(x\) on \(i\) and \(1-x\) on \(j\), choosing either order for ties. Then \(V>0\) if and only if \(V_c>0\), precisely when the two distributions of posterior laws differ.

Indeed suppose \(V_c=0\). Reporting membership in any cut of the letters gives the binary entropy of \(x\) times the signed crossing weight, so every cut has nonpositive weight. Singleton cuts sum to zero, hence each vanishes. Cutting off \(\{i,j\}\) now gives \(c_{ij}+c_{ji}\ge0\). These too sum to zero, proving the result for equal odds. Otherwise the matrix is antisymmetric and agreement of the input marginals implies zero row sums. Group the letters into \(i,j,\) and the rest, preparing Bernoulli states of parameters \(0,1,t\) respectively. The grouped coefficients around this directed triangle are all \(c_{ij}\), with their negatives on the reverse edges. Writing \(h_2\) for binary entropy, the resulting value is

\[ c_{ij}\big[h_2(xt)-h_2((1-x)t)+O(t)\big]
 =c_{ij}\big[(2x-1)t\log(1/t)+O(t)\big].\]

The edge between \(0\) and \(1\) cancels and the edge between \(1\) and \(t\) is smooth at zero. Swapping the first two preparations reverses the sign, forcing \(c_{ij}=0\) for every pair. Conversely identical posterior distributions give zero for every preparation. This criterion concerns positivity alone. It does not compare a positive \(V_c\) with \(V\).

\section*{Contributions and review}
The author directed the research and contributed ideas that shaped the proof strategy. OpenAI coding agents developed
the arguments, compared them with prior work and wrote the paper.
A separate AI reading examined the sign reduction through the one-odds decision. The scalar tests and spectral cut are expanded here.
The manuscript has not undergone external peer review or formal verification. Human mathematical review is pending.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}